\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts,upquote}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Obstruction depth and rank queries}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Exponential Obstruction Depth and Rank-Query Complexity for Matroid Representability},
  pdfkeywords={matroid representability, rank oracles, information inequalities, span programs}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\newcommand{\F}{\mathbb F}
\newcommand{\cE}{\mathcal E}
\newcommand{\cL}{\mathcal L}
\newcommand{\cA}{\mathcal A}
\newcommand{\cC}{\mathcal C}
\newcommand{\eps}{\varepsilon}
\newcommand{\Scal}{\mathcal S}
\setlist{itemsep=2pt,topsep=4pt}

\allowdisplaybreaks[2]
\begin{document}
\title{Exponential Obstruction Depth and Rank-Query\\
Complexity for Matroid Representability}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
How many subset ranks must a certificate of nonrepresentability specify?
For every sufficiently large $N$ we construct an $N$-element matroid $M$ outside the almost-entropic cone and every closed linear rank cone. It admits $b=2^{\Omega(N)}$ alternative matroids, each representable over every infinite field. Each alternative raises some ranks by one and preserves all others. No subset rank changes in two alternatives. Consequently any $b-1$ ranks of $M$ can be matched simultaneously while preserving all independent sets, singleton ranks and total rank. The maximum finite obstruction depth is $2^{\Theta(N)}$ in each of these cone models and for scalar representation over any infinite field. The examples have linear girth, cogirth and connectivity. On the known list of $b+1$ inputs, distinguishing $M$ from the alternatives with error at most $\eps<1/2$ costs exactly $(1-2\eps)b$ rank or independence queries in worst-case expectation. The construction encodes a chain of information constraints with span programs whose ranks after projection are independent of both the field and the location of the changed constraint.
\end{abstract}


\section{How many ranks witness failure?}\label{sec:main}
Suppose a proposed representation of a matroid must preserve all independent sets. How many subset ranks must one specify to rule out every such representation? We count size by the number of individual elements. Our examples have exponentially many ways to repair the failure of representability, yet on the original input each rank query rules out at most one of those repairs. The same examples lie outside two natural classes of closed cones, although the average of their repairs approximates them exponentially well.

Write $r=r_M$ for the rank of a matroid on a finite set $E$ of size $N$. A coordinate is a subset $S\subseteq E$. We use three classes $\cA$ of tables on $E$.
\begin{itemize}
\item $\Scal_K$ consists of ranks of matrices over an infinite field $K$, with one column per element, allowing zero columns.
\item $\cL_K$ is the closed conic hull of subspace ranks $S\mapsto\dim\sum_{e\in S}V_e$ over a field $K$. The spaces are finite dimensional, and $K$ may be finite.
\item $\cE$ is the closure of entropy tables of jointly distributed finite random variables, one per element. This is the almost-entropic cone \cite{mc43}.
\end{itemize}
All logarithms used for entropies are in base two. All tables vanish at the empty set. We suppress $E$ in class notation and use the same conventions on any finite label set.

\begin{definition}[Depth and width]\label{def:depth}
A witness $h\in\cA$ for $M$ satisfies
\[
 h(S)\ge r(S)\quad(S\subseteq E),\qquad h(E)=r(E),\qquad
 h(\{e\})=r(\{e\})\quad(e\in E).
\]
A test at $S$ asks for $h(S)=r(S)$. The \emph{obstruction depth} $\delta_{\cA}(M)$ is the least number of tests with no common witness, or $\infty$ if $r\in\cA$. Write $\Delta_{\cA}(N)$ for the maximum finite depth on $N$ elements, taking zero for an empty maximum.
The \emph{width} $w_j$ is the least size of a family of witnesses in which each list of at most $j$ tests is met by a single member. Set $w_j=\infty$ if no such family exists.
\end{definition}

Domination by a scalar witness preserves every independent set of $M$. A certificate based only on oracle answers imposes no such condition. For scalar representability, a depth lower bound therefore also bounds the length of rank certificates from below. The converse does not follow directly, since an ordinary matching table may lower untested ranks.

For a linear form $\Phi(h)=\sum_S c_Sh(S)$ its positive support is $\{S:c_S>0\}$ and its positive mass is $\sum_{c_S>0}c_S$. We count all subset coordinates, including singleton and total ranks if present. The connectivity function is
$\lambda_M(S)=r(S)+r(E\setminus S)-r(E)$.

\begin{theorem}[Simultaneous alternatives]\label{thm:main}
There are absolute constants $c>0$ and $R_0$ such that for integers $N,s$ with $s\ge1$ and $R=N-2s\ge R_0$ one can choose an integer $d\ge2$ and put
\[
 m=2^{d+1}-1,\qquad b=m-1\ge 2^{cR}
\]
so that the following holds. There are matroids $M,M_1,\ldots,M_b$ on the same $N$ elements with the same singleton and total ranks.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Each $M_i$ is representable over every infinite field. The tables $r_i=r_{M_i}$ belong to $\cE$ and to $\cL_K$ for every field $K$.
\item There are nonempty, pairwise disjoint families $\mathcal D_i\subseteq 2^E$ such that
\[
                    r_i(S)=r_M(S)+[S\in\mathcal D_i].
\]
Here and below $[P]$ equals one if $P$ holds and zero otherwise.
\item A homogeneous integer linear form $\Phi$ is nonnegative on $\cE$ and all $\cL_K$, but $\Phi(r_M)=-1$. Its positive support has size at most $2m+1$ and its positive mass is at most $4m+3$. For the linear cones alone there is such a form of positive mass at most $2m+1$.
\item Each of the $b+1$ matroids has girth and cogirth greater than $s$ and satisfies
$\lambda(S)\ge\min\{s,|S|,N-|S|\}$ for every $S$.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:depth}
In each class of Definition~\ref{def:depth}, the same $M$ satisfies
\[
 b\le\delta_{\cA}(M)\le 2m+1,\qquad w_j=j+1\quad(1\le j<b).
\]
In particular $\Delta_{\cA}(N)=2^{\Theta(N)}$. The conclusion holds with $s=\lfloor\alpha N\rfloor$ for every fixed $0<\alpha<1/2$, with constants in the exponent depending on $\alpha$.
\end{corollary}
\begin{proof}
Any $j<b$ tests exclude at most $j$ of the alternatives, so any $j+1$ of them suffice. Conversely, choose a failed test for each witness in a family of size at most $j$. Every witness fails somewhere by part (iii). The chosen tests defeat that family. This proves the width formula and the depth lower bound. A witness agreeing on all positive coordinates of $\Phi$ would have $\Phi(h)\le\Phi(r_M)<0$ by domination, giving the upper bound. Testing all $2^N-1$ nonempty subsets always suffices at finite depth. Apply the theorem with the stated $s$.
\end{proof}

The estimates do not determine the optimal exponential base. The construction also gives depth $2^{\Omega(N/\log N)}$ when $s=\lfloor N/2-N/\log_2 N\rfloor$.

\subsection*{Relation to prior work}
\paragraph{Certificates.}
Seymour \cite{seym} and Jensen and Korte \cite{jk47} give early oracle lower bounds for matroid properties. Campbell's thesis \cite[Chapter 5]{camp} treats certification in both directions. In particular, the proof of Theorems 5.5.1--5.5.2, attributed there to Ben David, Campbell and Geelen, gives an exponential lower bound on the number of independence answers certifying nonrepresentability. A rank answer can be recovered with at most $N$ independence queries by the greedy algorithm. Thus exponential lower bounds for ordinary certificates are already known. In the transversal construction of \cite[Lemma 5.5.4]{camp} an independent transversal becomes dependent. Here all changes go up, a requirement crucial to the positive-coefficient bounds in Section~\ref{sec:costs}. For a fixed prime $p$, Geelen and Whittle \cite{gw} give an $O(N^2)$ rank certificate of nonrepresentability over $\F_p$. Our finite-field assertion concerns the closed cone of subspace ranks.

\paragraph{Increasing selected ranks.}
Mayhew, Newman and Whittle \cite[Section 4, especially Lemma 4.6]{mayhew} use circuit-hyperplane relaxations to obtain representable alternatives. Kinser \cite{kin} and Dougherty, Freiling and Zeger \cite{dfz46} study linear rank inequalities on increasing numbers of variables. In the proof of \cite[Theorem 7]{dfz46} each vector $w_i$ increases the single coordinate $BC_i$ of a common vector. Our construction gives exponentially many disjoint sets of increases after counting all the elements needed to realize the labels. A single unconditional information inequality separates the same negative input from the almost-entropic cone and all the linear cones.

\paragraph{Proof strategy.}
Section~\ref{sec:queries} derives the oracle result directly from the disjoint changes. Section~\ref{sec:chain} gives an inequality in which a unit of mutual information must propagate along a list. In Section~\ref{sec:programs} we construct comparators that hide the threshold after projection. Section~\ref{sec:encode} uses two binary words to place exponentially many links on linearly many labels. Allowing one link to fail gives a linear rank table. Section~\ref{sec:points} converts these tables to ordinary matroids and proves Theorem~\ref{thm:main}. Section~\ref{sec:costs} gives quantitative consequences.

\section{Rank queries on the negative input}\label{sec:queries}
For the moment assume Theorem~\ref{thm:main}. A rank query returns $r(S)$ and an independence query returns $[r(S)=|S|]$. An algorithm may choose sets adaptively, has unlimited computation between queries and must halt almost surely. The error bound is required on each input. For each $N$ we allow a separate randomized decision tree, with arbitrary real branching probabilities. Its cost is the maximum over inputs of the expected number of queries. A certificate is a list of query-answer pairs consistent only with inputs having the specified answer within the promise.

\begin{theorem}[Known list]\label{thm:query}
Supply the algorithm with all $b+1$ tables from Theorem~\ref{thm:main}. An oracle gives access to one unknown member. The required output is NO on $M$ and YES on every $M_i$. For either kind of oracle the minimum cost at error $0\le\eps<1/2$ is
\[
                              (1-2\eps)b .
\]
The lower bound holds on $M$ itself. Within this promise, the shortest NO certificate has $b$ answers and every YES input has a one-answer certificate.
\end{theorem}
\begin{proof}
Run an algorithm on $M$. Mark $i$ if the run queries a set in $\mathcal D_i$. If $i$ is unmarked, running on $M_i$ with the same random tape gives precisely the same transcript, by induction on successive queries. By the union bound both runs are correct with probability at least $1-2\eps$, so the probability of marking $i$ on $M$ is at least $1-2\eps$. Sum over $i$. Disjointness allows at most one mark per query. This reasoning applies to independence answers as well.

For a matching upper bound, fix $S_i\in\mathcal D_i$ for each $i$. A basis $T_i$ of $M_i|S_i$ has size $r_M(S_i)+1$, so $T_i$ is dependent in $M$ and itself belongs to $\mathcal D_i$. Disjointness makes it dependent in every other alternative. Querying the $b$ sets $T_i$ thus suffices deterministically for either oracle. With probability $1-2\eps$ perform that procedure, with probability $\eps$ answer YES immediately, and otherwise answer NO immediately. The error is exactly $\eps$ on every input. The same sets give the stated certificates, since a transcript on $M$ leaving any $i$ unmarked also fits $M_i$.
\end{proof}

\begin{corollary}[A broader promise]\label{cor:oracle}
Fix $0<\alpha<1/2$ and $\eps<1/2$ with $\eps\ge0$. Restrict to inputs satisfying Theorem~\ref{thm:main}(iv) for $s=\lfloor\alpha N\rfloor$. Distinguishing matroids representable over every infinite field from matroids outside $\cE$ and every $\cL_K$ requires at least
$(1-2\eps)2^{c(1-2\alpha)N}$ expected queries on some input of the latter kind for all sufficiently large $N$. The same lower bound holds for deciding membership in any one of the three classes.
\end{corollary}
\begin{proof}
The two cases are disjoint by the finite-extension argument of Lemma~\ref{lem:fields} below. Any algorithm for one of these problems must work on the list in Theorem~\ref{thm:query}. Use $N-2s\ge(1-2\alpha)N$.
\end{proof}
\paragraph{Scope of the complexity statement.}
Equality in Theorem~\ref{thm:query} uses the known list. Corollary~\ref{cor:oracle} gives a lower bound on oracle access. For each size a finite truth table exists, independently of whether one algorithm can generate those tables for all sizes. This distinction matters for almost-entropic membership, for which Yashfe \cite[Theorem 1 and Section 7]{yashfe} proves uniform undecidability even on matroid ranks. We draw no running-time conclusion for succinct algebraic input.

\section{Propagating information along a list}\label{sec:chain}
Write $H(U)$ for a table entry, and use juxtaposition for union. Tuples may overlap. Put
\[
 H(U\mid W)=H(UW)-H(W),\quad
 I(U;V\mid W)=H(UW)+H(VW)-H(UVW)-H(W).
\]
Omitting the conditioning set means taking it empty. These expressions apply to entropy, subspace rank and abstract tables. For normalized, increasing, submodular tables (polymatroids), the two displayed quantities are nonnegative.

The linear inequality we use is the path case of the common-information tree theorem of Dougherty, Freiling and Zeger \cite[equation (25) and Theorem 3]{dfz46}. The entropy argument requires an additional estimate. We use one conditional copy \cite{dfz43} and count how often each of the two labels occurs. This gives an unconditional inequality, so passage to the closure uses continuity. For the distinction between conditional and unconditional inequalities see \cite{kr43}.

\begin{lemma}[Propagation along a list]\label{lem:chain46}
Let $A,B,X_1,\ldots,X_m$ be tuples, $m\ge2$, and put $C=X_1$. Choose $L_j\in\{A,B\}$ for $1\le j<m$. Write $n_A,n_B$ for the numbers of occurrences of the respective labels. Put
\[
 \alpha=I(A;B\mid C),\qquad \beta=I(B;C\mid A),\qquad
 \gamma=I(A;C\mid B).
\]
For the indicated classes the following inequality holds with the specified correction $D$.
\begin{equation}\label{eq:chain46}
 I(A;B)\le I(A;X_m)+\sum_{j=1}^{m-1} I(L_j;X_j\mid X_{j+1})+D,
\end{equation}
\[
 D_{\rm ent}=2\alpha+(n_A+1)\beta+n_B\gamma\quad(\cE),\qquad
 D_{\rm lin}=\alpha\quad(\cL_K,\ \text{every }K).
\]
Both forms (right minus left) have at most $2m+1$ positive coordinates. Their positive masses are at most $4m+3$ and $2m+1$, respectively. The form with $D_{\rm ent}$ works on all these cones.
\end{lemma}
\begin{proof}
\emph{Entropy.} For a finite law, sample $R$ from the law of $C$ conditional on $AB$, independently of all original variables given $AB$. In particular $(A,B,R)$ has the law of $(A,B,C)$. At the initial tuple we have
\[
                        I(A;B)\le I(R;C)+2\alpha .
\]
Indeed, $I(A;B)=I(A;R)+\alpha-\gamma$ and
\begin{align*}
 I(A;R)&\le I(R;C)+I(R;A\mid C),\\
 I(R;A\mid C)&\le I(RB;A\mid C)=\alpha+I(R;A\mid BC)\\
 &\le\alpha+I(R;AC\mid B)=\alpha+\gamma .
\end{align*}
The last equality uses $I(R;C\mid AB)=0$. At a link with $X=X_j$, $Y=X_{j+1}$ and $L=L_j$,
\begin{align*}
 I(R;X)-I(R;Y)
 &\le I(R;X\mid Y)\le I(L;X\mid Y)+I(R;X\mid LY)\\
 &\le I(L;X\mid Y)+I(R;AB\mid L).
\end{align*}
Here $I(R;X\mid LY)\le I(R;XY\mid L)\le I(R;AB\mid L)$ since $I(R;XY\mid AB)=0$. The last cost is $\beta$ for $L=A$ and $\gamma$ for $L=B$. At the terminal tuple,
\[
 I(R;X_m)\le I(A;X_m)+I(R;X_m\mid A)\le I(A;X_m)+\beta.
\]
Summing the link bounds telescopes from $C$ to $X_m$. Adding the two endpoint estimates gives $D_{\rm ent}$. Take limits for $\cE$.

\emph{Linear ranks.} For completeness let $W$ be the intersection of the two label spaces. Then $H(W)=I(A;B)$, and $H(W\mid C)\le\alpha$ because the image of the intersection in the quotient by $C$ lies in the intersection of the images. As $W$ lies in every $L_j$,
\[
 H(W\mid X_{j+1})\le H(W\mid X_j)+I(L_j;X_j\mid X_{j+1}).
\]
Indeed $I(W;X_j\mid X_{j+1})\le I(L_j;X_j\mid X_{j+1})$ and $H(W\mid X_jX_{j+1})\le H(W\mid X_j)$. Sum and use $I(W;X_m)\le I(A;X_m)$. Conic combinations and limits preserve validity. Since $D_{\rm ent}\ge D_{\rm lin}$ on polymatroids, the entropy form works as well.

\emph{Coefficient count.} Cancel $H(A)$ between the two endpoint terms and $H(X_m)$ against the last link. Outside $D$, the remaining positive contributions are
\[
 H(AB)+\sum_{j=1}^{m-1}\bigl(H(L_jX_{j+1})+H(X_jX_{j+1})\bigr).
\]
The correction adds positive terms only at $AB,AC,BC$. Its added positive mass is at most $2(m+2)$ for entropy, since $n_A+n_B=m-1$, and two for linear ranks. Add these to $2m-1$. Further identifications of coordinates can only reduce these bounds.
\end{proof}

\paragraph{Conditioning and grouping.}
For a fixed set $P$ one may substitute $H(PU)-H(P)$ for every $H(U)$ in \eqref{eq:chain46}. For finite laws apply the inequality to each conditional law and average. For subspaces take the quotient by the space for $P$. Take conic combinations where applicable and pass to limits. In expanding the form, keep the $-H(\varnothing)$ term in each unconditional mutual information until the substitution is complete. Each four-term expansion has coefficient sum zero, and the two empty-set contributions cancel. Thus the same mass and support bounds hold, including for overlapping groups.

\section{Comparisons with a fixed projected rank}\label{sec:programs}
A repair should affect only ranks involving its designated label. A small program deciding the repair is insufficient if its other ranks reveal which repair was chosen. We therefore keep track of the span after quotienting by the output line.

\subsection{Combining span programs}

A monotone span program, called a scheme here, consists of a nonzero target vector $z$ and a list of vectors assigned to participants. Its size is the length of the list. For a set $U$ of participants write $V_U$ for the span of their vectors and put
\[
 F(U)=[z\in V_U],\qquad Q(U)=\dim((V_U+\langle z\rangle)/\langle z\rangle).
\]
Thus the participant rank is $Q+F$. The function $Q$ is itself a linear rank table, implemented by projecting each vector to the quotient. We call it the projected rank. The construction from monotone formulas and the interpretation by span programs are standard \cite{beimel47}. We will track the entire projected rank as a parameter of a family of schemes varies.

\begin{lemma}[Composition and projected ranks]\label{lem:gates47}
Two schemes with data $(F,Q_F),(G,Q_G)$ give the following schemes at the sum of their sizes. Here $\vee$ and $\wedge$ act pointwise on bits.
\begin{center}
\begin{tabular}{lll}
\toprule
Operation & Access indicator & Projected rank\\
\midrule
Disjunction & $F\vee G$ & $Q_F+Q_G$\\
Conjunction & $F\wedge G$ & $Q_F+Q_G+(F\vee G)$\\
\bottomrule
\end{tabular}
\end{center}
Adding an independent participant-only linear rank $R$ adds $R$ to the projected rank and leaves access unchanged.
\end{lemma}
\begin{proof}
For disjunction identify the two target lines, identifying their generators, with independent complementary spaces. The span in the quotient is the direct sum of the two projections. A nonzero vector on the identified line requires at least one of the two old spans to meet its target line. For conjunction use a direct sum and take target $(z_F,z_G)$. Both old targets are necessary and sufficient. The participant rank is $Q_F+F+Q_G+G$. Subtract $F\wedge G$ to obtain the table. The last assertion follows by direct sum.
\end{proof}

If schemes in a family have projected ranks $Q_1,\ldots,Q_a$ whose \emph{sum} is independent of a parameter, any one of them can be made to have this common projected rank. Add independent projected copies of the other schemes. This costs at most the sum of their sizes. We apply this observation to bounded-size families only.

\begin{lemma}[Padding a fixed formula]\label{lem:pad47}
Consider a fixed monotone formula of bounded size. At each varying leaf one can choose either of two schemes whose two access values, as an unordered pair at each $U$, are independent of a parameter $\theta$. Suppose also that the sum of the two projected ranks is independent of $\theta$. Fixed leaves may use arbitrary fixed schemes. Then each choice of the leaves has a realization with projected rank independent of the choices and $\theta$, at cost at most $2^b$ times the sum of the maximum sizes at the leaf occurrences, where $b$ is the number of varying occurrences.
\end{lemma}
\begin{proof}
Make choices independently at all varying leaf occurrences, including repeats. For a fixed $U$, the multiset of leaf-value vectors is the Cartesian product of the leaf multisets, so it is independent of $\theta$ even if two occurrences refer to the same predicate. By Lemma~\ref{lem:gates47}, the sum of the projected ranks over all choices is the sum of leaf contributions, counted with uniform multiplicities, plus the sums of the disjunctions at conjunction gates. Each latter sum depends only on this multiset. Add the projected copies of the unselected formulas. With $b$ varying occurrences there are only $2^b$ choices. The parameter can include the field provided the fixed leaves also have field-independent access and projected ranks.
\end{proof}

\subsection{Encoding a word by a set}

A word of length $d$ uses participants $(j,0),(j,1)$ for each $1\le j\le d$. A subset $U$ has one of three types.
\begin{enumerate}
\item It is of type $\top$ if it contains both choices at some position, even if another position is empty.
\item It is a word if it contains exactly one choice at each position.
\item Otherwise it is of type $\bot$.
\end{enumerate}
For a predicate $P$ on words denote by $\widehat P$ the increasing access function equal to $P$ on words, one on $\top$, and zero on $\bot$. In this subsection write $F_1=\widehat 1$ and $F_0=\widehat 0$. Both have fixed schemes of size $O(d)$, since
\[
 F_0=\bigvee_j(x_{j,0}\wedge x_{j,1}),\qquad
 F_1=F_0\vee\bigwedge_j(x_{j,0}\vee x_{j,1}),
\]
where $x_{j,b}$ is the membership indicator. A literal uses one vector. The extensions preserve conjunctions and disjunctions, and
\begin{equation}\label{eq:pair47}
 \{\!\{\widehat P(U),\widehat{\neg P}(U)\}\!\}
 =\{\!\{F_1(U),F_0(U)\}\!\}
\end{equation}
as multisets. In particular the complement here is taken on words before extension.

We will also use fixed predicates on two words such as equality and the relation $a=b+1$ in ordinary binary notation, with no wraparound. On the union of the two groups of participants the same type convention applies. These fixed predicates and their complements have extensions of size $O(d)$. We give the construction to check field independence.

A deterministic finite automaton reading corresponding bits has a layered graph with the initial vertex as source, and all accepting vertices in the last layer identified to a sink. At each step include the edge for a bit pair if both literal participants are present. Implement it by a two-edge path with a private middle vertex, one edge per literal. Assign an edge the difference of the coordinate vectors of its endpoints and take as target the difference for source and sink. This computes undirected connectivity, by summing along a path and, conversely, summing coordinates on a component. On two words each nonterminal state has exactly one fully selected transition. Following transitions to the end gives the same terminal vertex at both ends of each selected transition, so undirected connectivity is exactly acceptance. Half paths ending at private vertices cannot change this. On any input, including an invalid word, the span of the selected differences has rank equal to the number of vertices minus the number of components, by choosing a spanning forest. Adjoining the target is the same as adjoining one more edge, so the projected rank is independent of the field as well. Use an isolated sink if necessary.

Equality needs only an agreement flag, and addition of one uses a carry bit and a failure flag reading from the least significant end. For a predicate computed correctly on words by a scheme $P_0$, apply $F_0\vee(F_1\wedge P_0)$ to enforce the prescribed values elsewhere. This costs $O(d)$ additional vectors.

\subsection{A linear construction over infinite fields}

Read the word from left to right. At each position before the last, one designated bit continues the computation and the other returns a prescribed bit. At the last position each choice returns its own prescribed bit. Call this an ordered decision list. Both signs of a comparison with a fixed word have this form. Continue on equality, decide on the first difference, and settle equality at the last bit. Constant answers are also allowed.

\begin{theorem}[A common projected rank in linear size]\label{thm:compare47}
Over every infinite field the extension of every such decision list on $d\ge1$ bits has a scheme of size $8d$. For a set $U$ let $E$ be the number of empty positions and $D$ the number of doubled positions. For every list and every infinite field the projected rank is
\begin{equation}\label{eq:projection47}
 Q(U)=3(d-E)+\min\{d-E+2D,\ d-1+E\}.
\end{equation}
In particular either sign of a threshold comparison has this rank, for all thresholds simultaneously. A fixed Boolean combination of a bounded number of these comparisons has size $O(d)$ and a common projected rank as the thresholds vary.
\end{theorem}

\begin{proof}
Use a basis consisting of the target $z$ and four groups
\[
 e_1,\ldots,e_{d-1},\qquad t_1,\ldots,t_d,\qquad
 y_1,\ldots,y_d,\qquad \ell_1,\ldots,\ell_d.
\]
Write $V=\langle e_1,\ldots,e_{d-1}\rangle$, $V_{<i}=\langle e_j:j<i\rangle$ and $T=\langle t_1,\ldots,t_d\rangle$. Give participant $(i,b)$ the following four vectors:
\begin{equation}\label{eq:columns47}
 t_i,\qquad
 v_{ib}=p_{ib}+q_{ib}+a_{ib},\qquad
 y_i+b g_i,\qquad \ell_i+bz .
\end{equation}
Set $e_0=0$ and $p_{ib}=e_{i-1}$. Choose $q_{ib}\in T$ and $g_i\in V\oplus T$ generically, with independent free coefficients. The fixed part $a_{ib}$ is $e_i$ for a continuation and $\eta z$ for a decision with answer $\eta\in\{0,1\}$. No continuation occurs at $d$.

From every occupied position $i\ge2$ select one available $v_{ib}$. On the rows $e_{i-1}$ for those positions, in increasing order, these columns form a lower triangular matrix with diagonal one. Indeed the only possible additional entry in $V$ is at $e_i$. Thus for $k$ occupied positions the rank in $V$ after discarding the $T$ and $z$ coordinates is at least $k-1$, in every characteristic.

The generic choices below amount to attaining maximal ranks after adding free rows or columns. Each condition requires a minor that can be made nonzero separately. There are only finitely many inputs. The product of the chosen minors is a nonzero polynomial, so over an infinite field one specialization works for every subset for this list. The actual coefficients may depend on both the field and the list. Formula~\eqref{eq:projection47} depends on neither.

\paragraph{The projected rank.}
Work modulo $z$. With $k=d-E$ occupied positions there are $n=k+D$ selected literals. The first vectors in \eqref{eq:columns47} span a $k$-space $T_U$ in $T$. The last two groups supply two new pivots per occupied position, in the $y$ and $\ell$ coordinates. At a doubled position the difference of the third vectors also supplies $g_i$, and the difference of the fourth vectors is zero in this quotient. It remains to count the $n$ columns $v_{ib}$ and the $D$ columns $g_i$ in
\[
                   V\oplus(T/T_U),\qquad \dim=d-1+E.
\]
The $V$-components of the $v$'s have rank $r\ge k-1$ by triangularity. Adding their $E$ free rows in $T/T_U$ raises this to $\min\{n,r+E\}$, since arbitrary rows can complete a row basis. In particular it is at least $\min\{n,d-1\}$. Now the $D$ generic columns can fill up to the ambient dimension.
\begin{itemize}
\item If $D<E$, then $n\le d-1$. All $n$ columns are independent and $n+D\le d-1+E$, so all $D$ extra columns also contribute.
\item If $D\ge E$, then $n\ge d$. There are already at least $d-1$ independent columns. The $D$ additional columns suffice to reach $d-1+E$.
\end{itemize}
This proves \eqref{eq:projection47}, which also holds directly at the empty input. The two counts explain the role of the extra coordinates. A missing position leaves a free row, while a doubled position supplies a free column.

\paragraph{Access.}
A doubled position reveals $z$ by the last pair of vectors in \eqref{eq:columns47}. With no doubles and at least one empty position the projected rank is $4k$, the number of selected vectors, so the span cannot contain $z$. On a word all $t_i$ are available. Discard the $y$ and $\ell$ pivots and work modulo $T$. Of the $d$ remaining columns the projections on $V$ have rank exactly $d-1$. Let $i$ be the first decision. All previous columns are triangular with diagonal one and span $V_{<i}$ without using $z$. The column at $i$ therefore gives a relation modulo $z$ whose lift has value $\eta z$. This relation generates the entire one-dimensional relation space. Thus $z$ is available exactly when $\eta=1$, independent of every later bit.

Finally push negations to the comparisons on words and use Lemma~\ref{lem:pad47} with the two signs. Their access values satisfy \eqref{eq:pair47}. This proves the Boolean assertion.
\end{proof}

\begin{example}[Why the auxiliary columns are needed]
Take $d=3$ and a set containing both choices at the first position, one at the second, and neither at the third. Here $E=D=1$. After the six pivots, the three comparison columns have rank at least two in a three-dimensional space. The extra column $g_1$ ensures rank three even if the second bit ends the comparison. Thus $Q=9$ and the participant rank is ten. Changing the decision rule cannot be detected at this input.
\end{example}

\section{One obstruction with exponentially many repairs}\label{sec:encode}
We now specify the information values needed in \eqref{eq:chain46}. First we describe the list $X_j$ and prescribe three numbers for every participant subset. We then show how to realize the prescription after releasing any one link.

\subsection{Two groups of bits and a long list}

Write $[k]=\{1,\ldots,k\}$. Use two disjoint groups of $2d$ participants each, with the types $\bot$, word and $\top$ of Section~\ref{sec:programs}. Identify words in each group with the integers $0,\ldots,q-1$, $q=2^d$. Order the types by putting $\bot$ below all words and $\top$ above all words, distinct words incomparable. Passing to a larger subset can only increase its type in this order. On the product of the two orders put $m=2q-1$ and consider the list
\begin{align}
 X_{2a+1}&=(a,a) &&(0\le a<q),\nonumber\\
 X_{2a+2}&=(a+1,a) &&(0\le a<q-1).
 \label{eq:zig47}
\end{align}
Each $X_j$ is also a genuine participant subset, taking the indicated word in each group. For a participant subset $U$, let $Z(U)$ be the indices whose pairs are at most its type. This uses the order on types, not ordinary subset containment. A doubled position is deliberately allowed to stand for every word of its group.

\begin{center}
\begin{tabular}{ll}
\toprule
Type of $U$ & $Z(U)$\\
\midrule
At least one $\bot$ & $\varnothing$\\
Two words & $\{j\}$ if the pair is $X_j$, otherwise $\varnothing$\\
$(a,\top)$ & $\{2a,2a+1\}\cap[m]$\\
$(\top,b)$ & $\{2b+1,2b+2\}\cap[m]$\\
$(\top,\top)$ & $[m]$\\
\bottomrule
\end{tabular}
\end{center}
In particular $Z(X_j)=\{j\}$. Consecutive pairs keep one word fixed and change the other. The union of two different words has a doubled position. Hence $Z(X_j\cup X_{j+1})=\{j,j+1\}$. No restriction on the number of changing bits is necessary. The last hit deserves attention. Both $(q-1,q-1)$ and $(\top,q-1)$ give $Z=\{m\}$. A repair may therefore change several coordinates. Disjointness will be required between different repairs.

\subsection{The prescription at each set of hits}
Let $d\ge2$ and alternate labels $L_j=A$ for odd $j$ and $L_j=B$ for even $j$, $1\le j<m$. Thus the last label is $B$. The intended values on $U$ are
\[
 u=I(A;U),\qquad v=I(B;U),\qquad w=I(A;B\mid U),
\]
with $I(A;B)=1$. To prescribe $u,v$ write $u=r_A$, $v=r_B$. For $L=A,B$ define
\[
 r_L=
 \begin{cases}
 0 & Z=\varnothing,\\
 0 & Z=\{m\},\ L=A,\\
 2 & Z=\{j\},\ j>1,\ L_{j-1}=L,\\
 1 & \text{all other single hits},\\
 2+[L_j\ne L] & Z=\{j,j+1\},\\
 4 & Z=[m].
 \end{cases}
\]
The two special single-hit cases are disjoint because $L_{m-1}=B$. We use $Z=Z(U)$ throughout. For a repair at link $i$, $1\le i<m$, set
\begin{align*}
 w&=1-[Z=\{1\}]+[|Z|\ge2],\\
 f_i&=[Z\cap[i]\ne\varnothing],\quad
 \delta_i=[Z=\{i+1\}],\\
 u_i&=u-[L_i=A]\delta_i,\quad
 v_i=v-[L_i=B]\delta_i,\quad w_i=w+\delta_i .
\end{align*}
The first function below records whether a shared line is present. The next two count private lines, and the last counts additional intersections created by quotienting. The four functions to implement are
\begin{equation}\label{eq:levels47}
       f_i,\qquad u_i-f_i,\qquad v_i-f_i,\qquad w_i-1+f_i .
\end{equation}

\begin{lemma}[Nine levels]\label{lem:four47}
The functions in \eqref{eq:levels47} are nonnegative and increasing with maxima $1,3,3,2$. For each $d\ge2$ there is a table $Q(U)$ such that for every infinite field and every $i$ the nine positive level indicators have schemes of total size $O(d)$ whose projected ranks sum to $Q(U)$ on \emph{every} participant subset $U$. The implied constant is absolute.
\end{lemma}
\begin{proof}
For nonempty proper $Z$ put $j=\min Z$, $\sigma=[j\le i]$ and $\tau=[j\le i+1]$. Substitution gives the following four values in the order of \eqref{eq:levels47}.
\begin{center}
\begin{tabular}{lcccc}
\toprule
Hits & $f_i$ & $u_i-f_i$ & $v_i-f_i$ & $w_i-1+f_i$\\
\midrule
$\varnothing$ & 0 & 0 & 0 & 0\\
$\{1\}$ & 1 & 0 & 0 & 0\\
$\{j\}$, even $j$ & $\sigma$ & $2-\tau$ & $1-\sigma$ & $\tau$\\
$\{j\}$, odd $j>1$ & $\sigma$ & $1-[j=m]-\sigma$ & $2-\tau$ & $\tau$\\
$\{j,j+1\}$, even $j$ & $\sigma$ & $3-\sigma$ & $2-\sigma$ & $1+\sigma$\\
$\{j,j+1\}$, odd $j$ & $\sigma$ & $2-\sigma$ & $3-\sigma$ & $1+\sigma$\\
$[m]$ & 1 & 3 & 3 & 2\\
\bottomrule
\end{tabular}
\end{center}
At $j=m$ one has $\sigma=0$. All entries are nonnegative and bounded by the last row. A singleton can enter only a pair containing its index or the full set. At the step from $\{j\}$ to $\{j,j+1\}$ the first coordinate stays fixed and neither label value decreases. From $\{j+1\}$ to this pair, $f_i$ increases only for $i=j$. In that case the value at the receiving singleton for label $L_j$ was reduced by one, and the other label reaches three on the pair. The last column increases weakly in both transitions. This proves monotonicity.

Fix a positive level of one of the four functions and write $F$ for its indicator. Only the levels up to the respective full-set values are needed. Write
\[
 P(a,b)=F(a,b),\qquad P_1(a)=F(a,\top),\qquad P_2(b)=F(\top,b)
\]
on word arguments. Denote their extensions by hats, using the two groups jointly for $P$ and just the appropriate single group for $P_1,P_2$. Then
\begin{equation}\label{eq:factor47}
                  F=\widehat P\wedge\widehat P_1\wedge\widehat P_2 .
\end{equation}
Indeed on two words a true $P$ forces both one-word predicates by monotonicity. With one doubled group the joint extension is one and the other group decides. With a bottom coordinate the corresponding one-word extension vanishes. At the top pair all three extensions are one.

We detail the size of the predicates in this factorization. On $(a,\top)$ the first position is exceptional at $a=0$ and otherwise the smaller index is $2a$. On $(\top,b)$ the last position is exceptional at $b=q-1$ and the smaller index is $2b+1$. The first label of a pair is determined by the parity of this smaller index. Thus every one-word level predicate is a Boolean combination of a bounded number of comparisons with constants depending on $i$ and $d$. On two words, check $a=b$ and $a=b+1$. In the first case the hit is $2a+1$, in the second $2a$. The tests for a first or last hit, a hit in $[i]$ and equality to $i+1$ are again comparisons of a single word. All other cases have zero hits. The number of comparisons and the Boolean formula size here are bounded by absolute constants, since the possible values of the four functions lie in fixed finite sets. The arithmetic $2a$ and $2a+1$ can be moved to the thresholds by rounding.

For a comparison on $a$ alone used inside the joint predicate, use the equivalence
\[
             a\le t\quad\Longleftrightarrow\quad 2^d a+b\le 2^d(t+1)-1 .
\]
Apply Theorem~\ref{thm:compare47} on the concatenated $2d$ bits, reversing the word order for a comparison on $b$. This enforces the joint type convention even on invalid inputs. For the fixed relations use the automata in Section~\ref{sec:programs}. Push negations to the word predicates before extension. By the table, for each level the hit type, parity, endpoint flags, $\sigma$ and $\tau$ determine a fixed truth table. Write the accepting rows as a disjunction of conjunctions. Only the thresholds depend on $i$ and $d$, and out-of-range thresholds supply constants. In particular the number of varying leaf occurrences in Lemma~\ref{lem:pad47} is bounded independently of $d$. Lemma~\ref{lem:pad47} applied to the resulting monotone formula, including \eqref{eq:factor47}, makes each projected rank independent of both $i$ and the field. There are nine levels, so summing preserves the linear size bound.
\end{proof}

\subsection{Recovering the whole table}
Let $\mathcal P$ be the $4d$ participants and $\mathcal T=\mathcal P\cup\{A,B\}$. Use the common projected rank of Lemma~\ref{lem:four47} and set
\[
 p(U)=Q(U)+u(U)+v(U)+w(U)-1+[U\ne\varnothing].
\]
For $U\subseteq\mathcal P$, suppressing its occurrence on the right, define a table $h$ on $\mathcal T$ by
\begin{equation}\label{eq:table}
\begin{aligned}
 h(U)&=p,                &h(AU)&=6+p-u,\\
 h(BU)&=6+p-v,            &h(ABU)&=12+p-u-v-w .
\end{aligned}
\end{equation}
Define $h_i$ by substituting $u_i,v_i,w_i$. Their sum is unchanged, so $p$ stays fixed.

\begin{proposition}\label{prop:small}
The table $h$ is an integer polymatroid with positive singleton ranks summing to at most $K_0d$ for an absolute integer $K_0$. It violates both versions of \eqref{eq:chain46} by one. Every $h_i$ is a subspace rank over every infinite field and
\begin{equation}\label{eq:diff}
 h_i(S)-h(S)=[S\cap\{A,B\}=\{L_i\}]\,[Z(S\cap\mathcal P)=\{i+1\}].
\end{equation}
In particular all tables have the same singleton and total ranks.
\end{proposition}
\begin{proof}
Fix $i$ and an infinite field. Use the nine schemes in independent spaces, with the following assignments of label vectors in the respective summands. A level of a function $g$ means the indicator $[g\ge k]$ for a positive integer $k$ up to its maximum.
\begin{center}
\begin{tabular}{lccl}
\toprule
Function & Levels & Target & Assignment\\
\midrule
$f_i$ & 1 & $z$ & Both labels receive $z$\\
$u_i-f_i$ & 3 & $z$ & Only $A$ receives $z$\\
$v_i-f_i$ & 3 & $z$ & Only $B$ receives $z$\\
$w_i-1+f_i$ & 2 & $x+y$ & $A$ receives $x$, $B$ receives $y$\\
\bottomrule
\end{tabular}
\end{center}
In the last row enlarge the target line to a plane with independent $x,y$, identifying $z$ with $x+y$. The old complementary space stays independent of that plane. Give all participants one further common nonzero vector in a fresh summand, with neither label present there. This ensures positive participant ranks and contributes $[U\ne\varnothing]$.

The two labels have dimensions six each and together dimension eleven. The sum of the nine access indicators is $f_i+(u_i-f_i)+(v_i-f_i)+(w_i-1+f_i)=u_i+v_i+w_i-1$. Thus the participant rank is $p$. The shared line and the private lines give $I(A;U)=u_i$ and $I(B;U)=v_i$. In the plane summands the participant space meets the plane in at most the target line, so it meets neither label line nontrivially. After quotienting by the participant space, the two label lines in a plane coincide precisely when the level is attained. The shared line contributes $1-f_i$ to the conditional intersection dimension. Consequently
\[
                   I(A;B\mid U)=(1-f_i)+(w_i-1+f_i)=w_i .
\]
Solving these identities gives exactly \eqref{eq:table} with the subscripted values. This realizes $h_i$. Its singleton ranks sum to at most the number of participant and label vectors, bounded by $K_0d$ by Lemma~\ref{lem:four47}.

Equation~\eqref{eq:diff} follows by subtraction. At $L_iX_{i+1}$ the change occurs, and on any given coordinate at most one $i$ changes the value. No change occurs on a singleton or the full set. Each normalization, monotonicity or submodularity condition on $h$ involves at most four coordinates. Since $m-1\ge6$, some $h_i$ agrees on all those coordinates. Thus every such condition holds for $h$, which is integral by construction.

For $h$, $I(A;B)=1$ and the three prescribed numbers at $X_1$ are $(1,1,0)$. The chain rule gives $I(A;X_1\mid B)=u-1+w=0$ and similarly for $B$, so $\alpha=\beta=\gamma=0$ and both corrections vanish. At $X_m$ one has $u=0$. Finally,
\[
 I(L_j;X_j\mid X_{j+1})=r_{L_j}(X_j\cup X_{j+1})-r_{L_j}(X_{j+1})=2-2=0 .
\]
The right side of \eqref{eq:chain46} vanishes. For $h_i$ the $i$th link costs one and all the other terms stay fixed.
\end{proof}

\begin{example}[The carry from $01$ to $10$]
For $d=2$ the seven pairs, in order, are
\[
 (00,00),\ (01,00),\ (01,01),\ (10,01),\ (10,10),\ (11,10),\ (11,11).
\]
The third link changes both bits of the first word. The union has type $(\top,01)$ and hence exactly the two hits $3,4$. Its label is $A$. At $X_4$ the prescribed $(u,v,w)$ is $(2,1,1)$, whereas releasing link $3$ gives $(1,1,2)$. The sum stays four, so $h_3(ABX_4)=h(ABX_4)$. With only the first label present, $h_3(AX_4)=h(AX_4)+1$. On the union of the third and fourth pairs nothing changes. Thus $I(A;X_3\mid X_4)$ increases from zero to one. The same rule works across a carry of any length.
\end{example}

\section{From labels to individual elements}\label{sec:points}
A rank query on a matroid can split every block of a grouped construction. We first show that even such a query detects at most one repair.

\subsection{The natural matroid}
Use the natural matroid construction \cite[Section 2]{natural36}. For an integer polymatroid $g$ on $\mathcal T$, take disjoint blocks $B_e$ with $|B_e|=g(\{e\})$, set $B_J=\bigcup_{e\in J}B_e$ and put
\begin{equation}\label{eq:natural}
        \rho_g(S)=\min_{J\subseteq\mathcal T}\bigl(g(J)+|S\setminus B_J|\bigr)
        \quad(S\subseteq B_{\mathcal T}).
\end{equation}

\begin{lemma}\label{lem:natural}
The function $\rho_g$ is a matroid rank with $\rho_g(B_J)=g(J)$. If $g$ is a subspace rank over an infinite field $K$, this matroid is representable over $K$.
\end{lemma}
\begin{proof}
The minimum is normalized and increasing, and each one-element increment is at most one. For minimizers $J,H$ at $S,T$ respectively, counting one element at a time gives
\[
 |S\setminus B_J|+|T\setminus B_H|
 \ge |(S\cup T)\setminus B_{J\cup H}|+|(S\cap T)\setminus B_{J\cap H}|.
\]
Add submodularity of $g$ to obtain submodularity of $\rho_g$. Integrality gives a matroid rank. The term indexed by $J$ gives the upper bound at $B_J$, and for every $H$,
$g(J)\le g(H)+\sum_{e\in J\setminus H}g(\{e\})=g(H)+|B_J\setminus B_H|$.

Suppose $g$ is realized by subspaces $V_e$. Choose one vector in $V_e$ for each slot of $B_e$. Their ranks are bounded above by \eqref{eq:natural}. For any independent set $I$ of $\rho_g$, each $T\subseteq I$ has size at most the dimension of the sum of the spaces assigned to its slots, by the whole-block equality. Rado's theorem \cite{rado} gives independent representatives for $I$ (one may use a basis of each assigned space as its list). In coordinates on the slots, some determinant for $I$ is therefore a nonzero polynomial. The finite product over the independent sets is nonzero and can be made nonzero over $K$. All required independent sets are then realized at once.
\end{proof}

Apply this to $h,h_i$, with the same blocks. For a fixed $S$ choose \emph{one} minimizing $J$ for $h$. Then
\begin{equation}\label{eq:min}
           0\le\rho_{h_i}(S)-\rho_h(S)\le h_i(J)-h(J)\quad\text{for all }i.
\end{equation}
Even when several minimizers tie, the right side for this single $J$ is positive for at most one $i$. This proves disjointness and unit size of all nonzero differences. Whole blocks preserve their nonemptiness and the gap in \eqref{eq:chain46}.

\subsection{Controlling size and connectivity}
A free extension adds a point freely in the span of the entire matroid. Its rank on a set is the old rank on the original part plus the number of new points in the set, capped at the old total rank. A free coextension is the dual operation. Both preserve representability over an infinite field, by avoiding the finitely many proper spans in a representation and using duality.

\begin{lemma}\label{lem:pad}
Let $\rho$ be a matroid rank of total rank $r$ on $E_0$. Add $t$ successive free coextensions $P$, followed by $t$ successive free extensions $D$. Then
\begin{equation}\label{eq:pad}
 \rho'(X)=\min\{r+t,\ |X|,\ \rho(X\cap E_0)+t+|X\cap D|\}.
\end{equation}
The resulting matroid satisfies the bounds in Theorem~\ref{thm:main}(iv) with $s=t$, and $\rho'(P\cup S)=t+\rho(S)$ for $S\subseteq E_0$.
\end{lemma}
\begin{proof}
Dualizing the free extension formula and iterating gives rank
$\rho_P(Y)=\min\{|Y|,\rho(Y\cap E_0)+t\}$ on $E_0\cup P$. Adding the extensions gives \eqref{eq:pad} and the claimed identity. Every set of size at most $t$ is independent. In the dual the last $t$ operations are free coextensions, so all such sets are also coindependent.

In a partition $(X,Y)$, if one part spans, the connectivity is the other part's rank, at least the minimum of $t$ and its size. Otherwise neither cap at $r+t$ binds, and
\[
 \rho'(X)+\rho'(Y)=\rho_P(X\setminus D)+\rho_P(Y\setminus D)+t\ge r+2t
\]
by submodularity. Subtract $r+t$.
\end{proof}

\begin{lemma}\label{lem:fields}
A matroid representable over every infinite field has rank in $\cE$ and in $\cL_K$ for every field $K$.
\end{lemma}
\begin{proof}
Only finite fields need an argument for the linear cones. Represent over $\overline{\F}_q$ and take a finite extension $\F_{q^a}$ containing the finitely many matrix entries. Regard each column span over that extension as an $\F_q$-subspace. Every dimension of a sum is multiplied by $a$, which can be divided out in the cone. To obtain the entropy assertion take such a matrix over a finite field of size $Q$ and evaluate a uniform random linear functional on its columns. The entropy on each subset is its rank times $\log_2 Q$. Use the cone property of $\cE$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Set $d=\lfloor R/K_0\rfloor$, taking $R_0$ sufficiently large. The natural matroids use the same $n_0\le K_0d\le R$ points and have common total rank. If $N-n_0$ is odd, add a free extension to each, increasing $n_0$ by one. This still gives $n_0\le R$ by parity. Now use Lemma~\ref{lem:pad} with $t=(N-n_0)/2\ge s$. Each formula takes a common minimum with terms independent of $i$ and uses only one original rank. Thus \eqref{eq:min} still guarantees disjoint unit changes. Substituting $P\cup B_J$ restores the original differences, so no repair disappears. Lemmas~\ref{lem:natural} and~\ref{lem:fields} give part (i). The matroids themselves are fixed because $Q(U)$ is independent of the field and all subsequent rank formulas are combinatorial.

Apply both versions of \eqref{eq:chain46} with conditioning set $P$ and substitute the blocks for their labels. Both forms have integer coefficients and the stated support and mass bounds. Each evaluates to $-1$ by the identity of Lemma~\ref{lem:pad} and Proposition~\ref{prop:small}. Finally $b=2^{d+1}-2\ge2^d\ge2^{R/(2K_0)}$ for large $R$. This proves all claims.
\end{proof}

\section{Consequences for approximation and minors}\label{sec:costs}

\subsection{One-sided error and the cost of separation}
Let $\cC$ be $\cE$ or any $\cL_K$. For the matroid $M$ of Theorem~\ref{thm:main}, put
\[
 d_{\cC}(M)=\min_{h}\max_{S\subseteq E}\bigl(h(S)-r_M(S)\bigr),
\]
where $h$ ranges over the witnesses of Definition~\ref{def:depth} in $\cC$. They form a nonempty compact set by closedness, monotonicity and fixed total rank. For an integer $g\ge1$, let $P_{\cC}(M,g)$ be the minimum positive mass of an integer linear form nonnegative on $\cC$ with value at most $-g$ on $r_M$.

\begin{theorem}\label{thm:cost}
Every real linear form nonnegative on all $r_i$ and negative on $r_M$ has at least $b$ positive coordinates. Put $B_{\cE}=4m+3$ and $B_{\cL_K}=2m+1$. For either kind of cone,
\[
 \frac1{B_{\cC}}\le d_{\cC}(M)\le\frac1b,\qquad
 bg\le P_{\cC}(M,g)\le B_{\cC}g.
\]
The corresponding minimum one-sided error for $\Scal_K$ is exactly one.
\end{theorem}
\begin{proof}
For each $i$ at least one positive coefficient must occur in $\mathcal D_i$ in order to increase the value of the form. These coordinates are distinct. The average of the $r_i$ is a cone witness with maximum excess $1/b$. A form of positive mass $p$ can gain at most $p\eta$ on a dominating witness of maximum excess $\eta$. Using the average yields $p\ge bg$ for a gap of $g$. Use the corresponding form $\Phi_{\cC}$ from Theorem~\ref{thm:main}(iii) and a minimizing witness for the lower error bound. The form $g\Phi_{\cC}$ gives the upper mass bound. Finally, scalar ranks are integral, $M$ is not representable and every $M_i$ has maximum excess one.
\end{proof}

Thus for fixed $0<\alpha<1/2$ and $s=\lfloor\alpha N\rfloor$ the same tables have exponentially small conic error and require exponentially many positive coordinates. A bound on positive support alone would not give the upper estimate on mass.

\subsection{What survives on minors}
For a matroid rank $r$, a conditioning set $P$ and arbitrary subsets $S_1,\ldots,S_a$ of the ground set, define the conditioned union table by
\[
              J\longmapsto r\left(P\cup\bigcup_{j\in J}S_j\right)-r(P)
              \qquad (J\subseteq[a]).
\]
The sets need not be disjoint.

\begin{proposition}\label{prop:minor}
On every minor of $M$, any list of fewer than $b$ tests admits a common witness table representable over every infinite field. Every conditioned union table on at most $d$ variables on every such minor is a subspace rank over each infinite field. On $M$ itself, a conditioned union table on $4d+2$ variables violates an entropy inequality.
\end{proposition}
\begin{proof}
Write the minor as $M/C'\setminus D'$ and choose a basis $I$ of $C'$ in $M$. For each prescribed set $S$ of the minor, test $S\cup I$ in $M$. By disjointness there is one index $i$, chosen before selecting a field, whose alternative is exact on all these tests. It keeps $I$ independent by domination. Contract $I$ in its representation and restrict to the retained elements. The result dominates the minor and is exact on the prescribed sets since $r_M(S\cup C')=r_M(S\cup I)$.

Set columns corresponding to loops of the target minor equal to zero. Domination persists by applying it to each set with the target loops removed. If the total rank still exceeds the target rank $k$, project generically to dimension $k$. This replaces each rank $x$ by $\min(x,k)$, since finitely many independent sets of size at most $k$ can be preserved simultaneously over an infinite field. For $k=0$ use the zero map. Both operations preserve the exact tests, as ranks can only decrease and domination persists. Nonloop singleton ranks are one. In fact, if $Z_0$ denotes the loops of the minor, the resulting witness has rank
\[
 S\longmapsto\min\{k,\ r_i((S\setminus Z_0)\cup I)-|I|\}.
\]
This table is independent of the field, so Lemma~\ref{lem:fields} applies as well.

Contract $P$ first and remove it from each $S_j$. There are at most $2^d-1<b$ nonempty unions to test. Grouping the columns of one exact witness gives the subspace rank on the requested variables. For the last assertion use the set $P$ of coextensions in Lemma~\ref{lem:pad} together with the $4d+2$ original blocks. The table is $h$ from Proposition~\ref{prop:small}.
\end{proof}

The existence of arbitrarily large excluded minors has strong precedents. Mayhew, Newman and Whittle \cite{mnw09} proved that every matroid representable over a fixed infinite field is a minor of an excluded minor for that field. Mat\'u\v{s} \cite[Theorems 1 and 2]{mat18} proved an analogous result for almost-entropic matroids, with obstructions detectable by the four-variable Zhang--Yeung inequality. Here we select obstructions on which even a growing number of variables fails to detect nonmembership.

\begin{corollary}\label{cor:excluded}
For each class $\cA$ separately, there are matroids of unbounded orders $n$ minimal under taking minors outside $\cA$ and having depth at least $2^{c_0n}$ for some absolute $c_0>0$. Their conditioned union tables on at most $\lfloor c_0 n\rfloor$ variables are linear over every infinite field.
\end{corollary}
\begin{proof}
Take $s=\lfloor N/4\rfloor$ and choose a minor of $M$ minimal outside the selected class. Its depth is finite and at least $b$ by Proposition~\ref{prop:minor} and Lemma~\ref{lem:fields}. Hence $2^n-1\ge b$, so $n$ is unbounded. Both $d$ and $\log_2 b$ are bounded below by a positive constant times $N\ge n$. Decrease that constant if needed.
\end{proof}

\paragraph{Number of variables.} For either cone, the worst case over $N$-element matroids outside it of the least number of variables in a violated homogeneous inequality, allowing union substitutions, is $\Theta(N)$. Indeed Proposition~\ref{prop:minor} and the finite-extension argument of Lemma~\ref{lem:fields} applied to grouped spans rule out $d$ variables on our examples with $s=\lfloor N/4\rfloor$. Separation in the closed convex cone gives the upper bound $N$, using one variable per element.

\paragraph{Comparison with the variable hierarchy.}
For linear ranks, growth in the variable count alone also follows from \cite[Theorem 7]{dfz46} by a short argument. The vector $v$ there has rank $2n$, with labels $A,B,C_1,\ldots,C_n$ of ranks $n,2n-2,2,\ldots,2$, and violates a linear rank inequality. Each linear $w_i$ raises only $BC_i$ from $2n-1$ to $2n$. For $n\ge5$ the four-coordinate argument in Proposition~\ref{prop:small} makes $v$ an integer polymatroid. On the $5n-2$ points of its natural matroid only the rank at the union $U_i$ of the blocks of $B,C_i$ changes. In \eqref{eq:natural} the term for $BC_i$ is at least the empty-set term on proper subsets of $U_i$ and at least the full-set term on sets meeting its complement. Generating $U_i$ by unions requires a generator meeting its private $C_i$ block, unusable for any other $U_j$. Thus on all unions of any fixed list of fewer than $n$ generators, a single linear alternative agrees with the target. Theorem~\ref{thm:main} achieves exponentially many disjoint increases with a common entropy separator.

\section*{Reproducible checks}
For a source named \texttt{paper.tex}, extract and run the embedded Python 3.10+ script with
\begin{verbatim}
sed -n 's/^%Q04 //p' paper.tex > verify.py
python3 verify.py
\end{verbatim}
It checks the conditional-copy identities for all label sequences with $2\le m\le9$ and both coefficient counts through $d=12$. It tests the $8d$ matrices over $\F_{2^{31}-1}$ through five bits, the automata through three bits and the level tables through six bits. Independent binary matrices on two-bit words test the nine levels using all minimal authorized sets. A separate small matroid tests the padding and minor formulas. These finite checks supplement the proofs.

\Needspace{13\baselineskip}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.


\begingroup\small
\begin{thebibliography}{99}
\bibitem{beimel47} A. Beimel, Secret-sharing schemes: A survey, in \emph{Coding and Cryptology}, Lecture Notes in Computer Science 6639 (2011), 11--46, \href{https://doi.org/10.1007/978-3-642-20901-7_2}{doi:10.1007/978-3-642-20901-7\_2}.
\bibitem{natural36} J. E. Bonin, C. Chun and T. Fife, The natural matroid of an integer polymatroid, \emph{SIAM J. Discrete Math.} 37 (2023), 1751--1770, \href{https://doi.org/10.1137/22M1521122}{doi:10.1137/22M1521122}, see also \href{https://arxiv.org/abs/2209.03786}{arXiv:2209.03786}, Section 2.
\bibitem{camp} R. Campbell, \emph{Disasters in Abstracting Combinatorial Properties of Linear Dependence}, Ph.D. thesis, University of Waterloo (2020), Chapter 5, \href{https://hdl.handle.net/10012/15866}{hdl:10012/15866}.
\bibitem{dfz46} R. Dougherty, C. Freiling and K. Zeger, Linear rank inequalities on five or more variables, \href{https://arxiv.org/abs/0910.0284v3}{arXiv:0910.0284v3} (2010).
\bibitem{dfz43} R. Dougherty, C. Freiling and K. Zeger, Non-Shannon information inequalities in four random variables (2011), \href{https://arxiv.org/abs/1104.3602}{arXiv:1104.3602}.
\bibitem{gw} J. Geelen and G. Whittle, Certifying non-representability of matroids over prime fields, \emph{J. Combin. Theory Ser. B} 117 (2016), 22--33, \href{https://doi.org/10.1016/j.jctb.2015.11.005}{doi:10.1016/j.jctb.2015.11.005}.
\bibitem{jk47} P. M. Jensen and B. Korte, Complexity of matroid property algorithms, \emph{SIAM J. Comput.} 11 (1982), 184--190, \href{https://doi.org/10.1137/0211014}{doi:10.1137/0211014}.
\bibitem{kr43} T. Kaced and A. Romashchenko, Conditional information inequalities for entropic and almost entropic points, \emph{IEEE Trans. Inform. Theory} 59 (2013), 7149--7167, \href{https://doi.org/10.1109/TIT.2013.2274614}{doi:10.1109/TIT.2013.2274614}.
\bibitem{kin} R. Kinser, New inequalities for subspace arrangements (2009), \href{https://arxiv.org/abs/0905.1519}{arXiv:0905.1519}.
\bibitem{mat18} F. Mat\'u\v{s}, Classes of matroids closed under minors and principal extensions, \emph{Combinatorica} 38 (2018), 935--954, \href{https://doi.org/10.1007/s00493-017-3534-y}{doi:10.1007/s00493-017-3534-y}.
\bibitem{mc43} F. Mat\'u\v{s} and L. Csirmaz, Entropy region and convolution, \emph{IEEE Trans. Inform. Theory} 62 (2016), 6007--6018, \href{https://doi.org/10.1109/TIT.2016.2601598}{doi:10.1109/TIT.2016.2601598}.
\bibitem{mnw09} D. Mayhew, M. Newman and G. Whittle, On excluded minors for real-representability, \emph{J. Combin. Theory Ser. B} 99 (2009), 685--689, \href{https://doi.org/10.1016/j.jctb.2008.12.003}{doi:10.1016/j.jctb.2008.12.003}.
\bibitem{mayhew} D. Mayhew, M. Newman and G. Whittle, Is the missing axiom of matroid theory lost forever?, \emph{Quart. J. Math.} 65 (2014), 1397--1415, \href{https://arxiv.org/abs/1204.3365}{arXiv:1204.3365}.
\bibitem{rado} R. Rado, A theorem on independence relations, \emph{Quart. J. Math.} 13 (1942), 83--89.
\bibitem{seym} P. D. Seymour, Recognizing graphic matroids, \emph{Combinatorica} 1 (1981), 75--78.
\bibitem{yashfe} G. Yashfe, On the recognition problem for limits of entropy functions (2025), \href{https://arxiv.org/abs/2509.06302}{arXiv:2509.06302}.
\end{thebibliography}
\endgroup
\end{document}